\documentclass[10pt,twoside,a4paper]{article}
\usepackage[width=176mm,height=250mm,centering,headheight=13pt,headsep=14pt,columnsep=6.6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathptmx,booktabs,microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks,bookmarksopen=true]{hyperref}
\newcommand{\byline}{Yunpeng Li}
\author{\byline}
\hypersetup{pdfauthor={\byline},
 pdftitle={Deliberate idleness in stochastic scheduling with few jobs},
 pdfsubject={Sharp job counts for expected total completion time},
 pdfkeywords={parallel machines, stochastic scheduling, elementary policies, deliberate idleness}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-12pt plus -3pt minus -2pt}{7pt plus 2pt minus 1pt}{\normalfont\bfseries\large}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-10pt plus -2pt minus -1pt}{5pt plus 1pt}{\normalfont\itshape}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheoremstyle{ex}{7pt plus 1pt}{6pt plus 1pt}{}{}{\bfseries}{.}{.45em}{}
\theoremstyle{ex}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathop{\rm E}\nolimits}
\newcommand{\eps}{\varepsilon}
\newcommand{\toptable}[2]{\refstepcounter{table}\label{#1}\par\smallskip
\noindent\begin{minipage}{\columnwidth}\small\raggedright
\textbf{Table \thetable}\par #2\par\vspace{4pt}\centering}
\newcommand{\closeTable}{\end{minipage}\par\smallskip}
\newcommand{\prose}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\shorttitle}{Deliberate idleness in stochastic scheduling with few jobs}

\begin{document}
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\twocolumn[%
\begin{minipage}{\textwidth}
\centering
\vspace*{-12pt}
{\fontsize{18}{22}\selectfont \shorttitle\par}
\vspace{5pt}
{\large\byline\footnotemark\par}
\vspace{8pt}
\hrule height .4pt
\vspace{6pt}
\begin{minipage}{\textwidth}
\noindent\textbf{Abstract}\par\smallskip
\noindent
We wish to minimize the expected total completion time of independent jobs on \(m\ge2\) identical parallel machines. How many jobs does it take for deliberate idleness to improve on every policy that keeps all machines busy while jobs are waiting? If decisions may be made at arbitrary times, the minimum is \(m+2\). If decisions may be made only at time zero and at job completions, the minimum is six for two or three machines and \(m+2\) for four or more. Requiring all machines to start work at time zero increases each minimum by one. All bounds are attained with absolutely continuous processing times.
\end{minipage}
\vspace{8pt}
\hrule height .4pt
\vspace{10pt}
\end{minipage}
]
\thispagestyle{plain}
\enlargethispage{14pt}
\footnotetext{The Chinese University of Hong Kong, Shenzhen.\newline
  \hspace*{1.8em}\textit{Email}\enspace\href{mailto:liyunpeng@cuhk.edu.cn}{liyunpeng@cuhk.edu.cn}}
\setcounter{footnote}{0}
\renewcommand{\thefootnote}{\arabic{footnote}}

\section{Introduction}

Consider two machines, one of which is idle while the other is processing a job. Several jobs are waiting. Suppose we propose to leave the first machine idle for a while. If the processing times are known, we can take the next job assigned to that machine and start it immediately. That job finishes earlier and no other job finishes later. What prevents us from doing the same if the processing times are random?

One difficulty is that the choice of the next job may depend on whether the second machine will soon be available. Uetz \cite[Example 4.4]{Uetz} gives an example with five jobs in which it pays to wait a short time to find out. The jobs have different weights, and the objective is to minimize the expected total weighted completion time. The policy must be prepared to act between completions.

Suppose now that the jobs have equal weights and that a decision to wait commits us to waiting until the next completion. In the situation just described, both machines will then be idle. By independence we shall have learned nothing about the waiting jobs. Yet it may still pay to wait.

The explanation is that we can then start two jobs simultaneously. Suppose that each of them takes either one or ten units of time. If they start together, the first completion tells us both processing times. If one job starts a little earlier and takes one unit, we may have to choose the next job before we know how long the other will take. In Section~\ref{sec:two} we use this observation to show that five waiting jobs can make the delay worthwhile. This is so even if we know exactly when the busy machine will become free. We also show why four waiting jobs cannot suffice.

We consider a set \(V=\{1,\ldots,n\}\) of jobs to be scheduled on \(m\) identical parallel machines. All jobs are available at time zero. Each machine processes at most one job at a time, and once started, a job runs to completion on the same machine. There are no precedence constraints. The processing times \(P_1,\ldots,P_n\) are independent, strictly positive random variables with known distributions and finite means. We denote a realization of \(P=(P_1,\ldots,P_n)\) by \(p=(p_1,\ldots,p_n)\). Let \(C_j\) be the completion time of job \(j\). In standard scheduling notation our problem is
\[
                 P\parallel \E\Big[\sum_{j\in V} C_j\Big].
\]
For stochastically ordered processing times, Weber et al.~\cite{WVW} show that scheduling in order of shortest expected processing time is optimal. This includes exponential processing times. In our examples some of the distribution functions cross.

\section{Scheduling policies}\label{sec:pol}

We follow the policy model of M\"ohring et al.~\cite{MRW} and the notation of Uetz \cite{Uetz}. At a decision time \(t\), a policy \(\Pi\) selects a set \(B(t)\) of jobs to start on the available machines and a tentative decision time \(t_{\rm tent}>t\). The set \(B(t)\) may be empty. The first decision is made at time zero. The next decision is made at the first job completion after \(t\) or at \(t_{\rm tent}\), whichever occurs first. The tentative time can be infinite.

Each decision is a measurable function of the history and an independent random seed. The history records starts, completions and elapsed times, with no observations of future processing requirements. All jobs must eventually start. We observe all completions at a decision time before any starts, even when \(t_{\rm tent}\) coincides with a completion. In proofs we fix the seed of a competing policy and average the resulting bounds over the seed.

A policy is \emph{elementary} if it always chooses \(t_{\rm tent}=\infty\). An elementary policy is \emph{greedy}, or \emph{non-idling}, if it starts as many jobs as possible at every decision. The policy may revise its list after each completion. To follow a list means to start the jobs in the order given, each as soon as a machine is free. A \emph{general} policy may use finite tentative decision times. Thus, for a job with possible processing times 1 and 10, a general policy can act at age 1 on learning that the job has yet to finish.

For a fixed seed, the policy maps each realization of the processing times to a vector of start times,
\[
           \Pi\colon p\longmapsto S(p)=(S_1(p),\ldots,S_n(p)).
\]
Since \(C_j=S_j+P_j\),
\[
 \E\Big[\sum_j C_j\Big]=
 \E\Big[\sum_j S_j\Big]+\sum_j\E[P_j].
\]
Thus we may take the expected sum of start times as the \emph{cost} of a policy. For a continuation we count only jobs yet to start and measure their start times from the current decision time.

For \(n\le m\) it is optimal to start all jobs at zero. For \(n>m\) we ask how many jobs it takes for one class of policies to improve upon another. We distinguish the unrestricted choice of \(B(0)\) from the requirement \(|B(0)|=m\). In the latter case a policy can first leave a machine deliberately idle when one of the initial jobs ends. The job that provides this decision time counts towards both the number of jobs and the objective function.

Both policies face the same initial restriction. For \(n>m\) a greedy policy starts \(m\) jobs at zero in either case.

\begin{theorem}\label{thm:main}
In each row of Table~\ref{tab:main} the entries give the smallest number of jobs for which a policy in the first class can have strictly smaller cost than every policy in the second. Each minimum can be attained with at most two possible processing times per job. It can also be attained with absolutely continuous processing times.
\end{theorem}

\toptable{tab:main}{Minimum number of jobs, according to the restriction on \(B(0)\).}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Comparison & Machines & None & \(|B(0)|=m\)\\
\midrule
Elementary vs.\ greedy & \(2\) or \(3\) & \(6\) & \(7\)\\
 & \(m\ge4\) & \(m+2\) & \(m+3\)\\
General vs.\ elementary & \(m\ge2\) & \(m+2\) & \(m+3\)\\
General vs.\ greedy & \(m\ge2\) & \(m+2\) & \(m+3\)\\
\bottomrule
\end{tabular*}
\closeTable

On a single machine a wait yields no information and can always be omitted. For two or more machines the following observation explains why \(m+2\) occurs so frequently in the table.

\begin{lemma}\label{lem:slots}
If \(d\ge1\) machines are idle and at most \(d+1\) jobs have yet to start, some greedy continuation is optimal among all policies.
\end{lemma}

\begin{proof}
Fix the seed. Until the first completion there is a single possible history of noncompletion. If at most \(d\) jobs are waiting, start them all now. Otherwise list the jobs the policy would start along this history. Extend the list arbitrarily to \(d\) jobs if necessary and start all \(d\) now.

On every realization, each job started strictly before the original first completion is on this list. Thus the new first completion is no later, whether it comes from the list or from a job already in process. Start the one remaining job at this completion. No ordered start time has increased. There are only finitely many initial lists, so the best one attains the minimum.
\end{proof}

Apply Lemma~\ref{lem:slots} at time zero if \(n\le m+1\). If \(|B(0)|=m\) and \(n\le m+2\), apply it at the first completion, when at most two jobs remain to be started. This proves all the lower bounds in Table~\ref{tab:main} except those in the first row.

Condition on the history at a decision time of an elementary policy. Unstarted jobs retain their original laws. A job \(j\) in process for \(s\) time units has remaining time distributed as \(P_j-s\) given \(P_j>s\). All these times are conditionally independent.

To see this, newly started jobs add independent variables. Suppose the jobs in process have independent remaining times with laws \(\mu_i\). For a nonempty set \(F\) of next finishers let \(\nu_F(dt)\) be the restriction of \(\prod_{i\in F}\mu_i\) to the diagonal with common time \(t\), projected onto that time. The joint law for this event and the other times \(r_i\) is
\[
          \nu_F(dt)\prod_{i\notin F}
               {\bf1}_{\{r_i>t\}}\,\mu_i(dr_i).
\]
Normalizing each surviving factor and subtracting \(t\) proves the assertion by induction, including ties. The conditional laws are understood almost surely. They are measurable in the elapsed times. Since there are finitely many batches at each decision and at most \(n\) completions, backward induction gives optimal elementary and greedy policies.

\subsection{An additional short job}\label{sec:round}

Our examples leave one machine idle at zero. To meet \(|B(0)|=m\) we shall put a short job on that machine. A competitor might postpone this job to obtain an extra decision time. The next lemma covers this possibility and will also let us pass to continuous distributions.

\begin{lemma}\label{lem:round}
Suppose the \(n\) original processing times are positive integer multiples of \(a>0\), with no restriction on \(B(0)\). Add independent increments in \([0,\delta]\), independent of \(P\). We may also insert one independent job of length in \((0,\delta]\). If \((n+1)\delta<a\), neither the minimum elementary cost nor the minimum greedy cost decreases.
\end{lemma}

\begin{proof}
We construct a policy on the original instance from an elementary policy on the modified one. Sample the increments, the optional length and the policy's seed independently of \(P\). Use primes for the modified schedule and write \(r(t)=a\lfloor t/a\rfloor\). We claim that we can realize
\[
      S_j=r(S'_j),\qquad
      C_j=r(C'_j),\qquad j\in V.
\]
In fact each simulated event time is a sum of processing times along a chain of distinct jobs, obtained by tracing starts back through triggering completions. All increments on this chain, including the optional length, total less than \(a\). Hence \(r(C'_j)-r(S'_j)=P_j\). The optional job starts and ends in a single interval \(I_k=[ka,(k+1)a)\).

Proceed by induction over these intervals. Every original job completing in the simulation in \(I_k\) was started in an earlier interval. By induction, precisely these jobs complete at \(ka\) in the original system. From their observed lengths, their simulated starts and the sampled increments we know their exact simulated finish times. We can now simulate the whole interval, giving the policy only its simulated observations in chronological order. No original job started in \(I_k\) can finish there. The sole possible further completion is that of the optional job, whose length was sampled in advance.

At \(ka\) start all original jobs that the simulation starts in \(I_k\). They fit, since all of them and the previous survivors run simultaneously just before \((k+1)a\). For \(k>0\), the first event in \(I_k\), if any, must be an original completion, since the optional job cannot carry over. Thus no intervening decision is needed. If the simulation is greedy, just before \((k+1)a\) either all original jobs have started or they occupy all machines. The constructed policy is then greedy too.

Finally \(\sum_{j\in V} S_j\le\sum_{j\in V}S'_j\) on every realization, even before charging the optional start. Taking expectations proves both assertions.
\end{proof}

Our discrete times are rational. Take a common unit \(a\) and add a job of length \(\delta<a/(n+1)\) at zero. Ignore its completion, retaining any planned decision time. This changes none of our other starts, and Lemma~\ref{lem:round} applies to every competitor. It suffices to treat the column without an initial restriction.

\section{Decisions between completions}\label{sec:between}

In the examples of Uetz \cite[Examples 4.2 and 4.4]{Uetz}, the choice of jobs depends on the number of available machines. For equal weights three jobs suffice to illustrate this point.

\begin{example}\label{ex:123}
Job 1 has processing time 3. Job 2 takes time 1 or 6, each with probability \(1/2\). Job 3 takes time 2 with probability \(4/5\) and time 8 with probability \(1/5\).
\end{example}

\begin{lemma}\label{lem:123}
For the jobs of Example~\ref{ex:123}, the unique optimal first job on one machine is job 1. On two machines the unique optimal initial pair consists of jobs 2 and 3.
\end{lemma}
\begin{proof}
On one machine, starting with job \(i\) gives minimum cost
\[
 2\E[P_i]+\min_{j\ne i}\E[P_j].
\]
The means are \(3,3.5,3.2\), respectively. For two machines we need only consider initial pairs, by Lemma~\ref{lem:slots}. The cost of starting \(i,j\) is \(\E[\min\{P_i,P_j\}]\). We obtain
\[
\begin{array}{c|ccc}
\text{First job}&1&2&3\\ \hline
\text{Cost on one machine}&9.2&10&9.4\\[3pt]
\text{First pair}&1,2&1,3&2,3\\ \hline
\text{Cost on two machines}&2&2.2&1.9
\end{array}
\]
Starting only one job on two machines would strictly delay the second start without advancing the third, by the proof of Lemma~\ref{lem:slots}.
\end{proof}

If we have to name one job before learning whether one or two machines will be available, there is a price to pay. Naming job 1 costs at least \(0.1\) extra on two machines. Naming job 2 or 3 costs at least \(0.2\) extra on one machine. We shall use this calculation repeatedly.

\begin{example}\label{ex:between}
To the three jobs of Example~\ref{ex:123} add \(m-1\) jobs, each of processing time \(\eps\) with probability \(1-q\) and 20 with probability \(q\), where
\[
               q=10^{-3},\qquad \eps=q^{m+1}.
\]
We refer to these jobs as the auxiliary jobs and call their two realizations short and long, respectively.
\end{example}

For \(m=2\) we have just four jobs. Start job 4 alone and wait until time \(\eps\). If it finishes then, start jobs 2 and 3, followed by job 1. If it is still in process, use the list \(1,3,2\) on the other machine. In the latter case no job ends at \(\eps\), so that this policy is not elementary. We chose 20 because jobs 1--3 together take at most \(3+6+8=17\).

\begin{proposition}\label{prop:between}
For every \(m\ge2\), a general policy for Example~\ref{ex:between} has smaller cost than every elementary policy.
\end{proposition}
\begin{proof}
Start all the auxiliary jobs at zero. If \(K\) of them are short, \(K+1\) machines are available at \(\eps\). Schedule jobs 1--3 optimally on these machines. The cost is \(3\eps+\E[W]\), where
\[
 W=\begin{cases}
 9.2&\text{if }K=0,\\
 1.9&\text{if }K=1,\\
 0&\text{if }K\ge2.
 \end{cases}
\]

Fix an elementary policy and its seed. If job 1 starts at zero, put \(A=\{K=1\}\). Otherwise put \(A=\{K=0\}\). We shall show that the excess over \(\E[W]\) is at least \(0.09\Pr(A)\), allowing the policy to postpone even the auxiliary jobs.

Observe the schedule at \(m\eps<1\). Every completion before 1 follows a chain of at most \(m-1\) short auxiliary jobs and occurs by \((m-1)\eps\). Thus every short auxiliary job already started has finished, and no further start is possible before 1. The observations leave the laws of jobs 1--3 unchanged. Let \(d\) count all jobs still waiting and \(k\) all jobs already finished. Since at most \(m\) jobs are in process, \(d\ge2-k\).

If an auxiliary job is still waiting, it is long with conditional probability \(q\). Thus \(\Pr(K=0\mid\text{history})\le q\). When \(d\ge2\), the conditional mean of \(W\) is at most \(1.9+9.2q\), whereas the waiting jobs cost at least 2. When \(d=1\), we have \(k\ge1\). A short last job would give \(K\ge2\), so the mean is at most \(1.9q\) and the waiting job costs at least 1. Both gaps are greater than \(0.09\).

Otherwise \(K\) is known. For \(K=1\) at most two of jobs 1--3 have started. With fewer than two the remaining starts cost at least 2. With two, the last start costs at least their minimum processing time, of mean at least \(1.9\), or at least 2 if job 1 is in the pair. For \(K=0\) all auxiliary jobs started at zero and run until 20. Either the first of jobs 1--3 starts at 20 or later, or it starts at zero. In the latter case the one-machine lower bounds apply since the total work of jobs 1--3 is at most 17. They give \(9.2\), or at least \(9.4\) if job 1 did not start at zero. For \(K\ge2\) use \(W=0\).

Hence the conditional excess over \(W\) is at least \(0.09\) times the conditional probability of \(A\). Since \(\Pr(K=1)=(m-1)(1-q)q^{m-2}\ge q^{m-1}=\Pr(K=0)\), averaging gives a cost of at least
\[
          \E[W]+0.09q^{m-1}>\E[W]+3\eps .\qedhere
\]
\end{proof}

\section{Two machines}\label{sec:two}

What if we insist that the wait end at a job completion? In Example~\ref{ex:between} with two machines, this would mean waiting 20 time units on precisely the outcome on which we need to start job 1. The following example uses a wait for a different purpose.

\begin{example}\label{ex:two}
Take jobs 1--3 of Example~\ref{ex:123}. Jobs 4 and 5 each take time \(h=1/10\) with probability \(1-q\) and time 20 with probability \(q\). Job 6 takes time \(\eps\). Here \(q=10^{-3}\) and \(\eps=10^{-9}\).
\end{example}

Start job 6 alone. At its completion start jobs 4 and 5 together. If they finish together, schedule jobs 2 and 3, followed by job 1. Otherwise use the list \(1,3,2\) on the first machine to become idle. This policy is elementary. We know in advance exactly when job 6 will finish.

\begin{proposition}\label{prop:two}
The policy just described has smaller cost than every greedy policy for Example~\ref{ex:two}.
\end{proposition}
\begin{proof}
For comparison, suppose jobs 4 and 5 start together at zero and job 6 is omitted. Denote the cost of scheduling jobs 1--3 as above by \(D\). With two short jobs we pay \(3h+1.9\), with one short job \(3h+9.2\), and with two long jobs \(60+1.9\). Hence
\begin{align*}
 D={}&2.2(1-q)^2+9.5\cdot2q(1-q)+61.9q^2.
\end{align*}
Our policy costs \(D+5\eps\), since five jobs start \(\eps\) later.

Suppose a greedy policy starts job 6 and one of jobs 4 and 5 at zero, and starts the other at \(\eps\). If the earlier job is short, at time \(h\) the policy has to start one of jobs 1--3. It cannot yet distinguish the case of two short jobs from that of just the earlier job being short. By Lemma~\ref{lem:123}, starting job 1 loses at least \(0.1\) in the first case. Starting job 2 or 3 loses at least \(0.2\) in the second. Hence the excess over \(D\) is at least
\begin{equation}\label{eq:choice}
 \min\{0.1(1-q)^2,\,0.2(1-q)q\}>5\eps.
\end{equation}
If jobs 4 and 5 have equal lengths, two of jobs 1--3 must start before any of the three finishes. Otherwise all three fit on the first machine released before the other becomes free. Delaying one release by \(\eps\) cannot reduce either comparison cost.

By Lemma~\ref{lem:other} below, changing the initial choice or the choice at \(\eps\) gives cost at least \(2.28(1-q)^2>D+5\eps\).
\end{proof}

\begin{lemma}\label{lem:other}
Fix the seed of a greedy policy in Example~\ref{ex:two}. Unless jobs 4 and 5 start at zero and \(\eps\) in some order, the cost conditional on both being short is at least \(2.28\). This holds even if their short times increase by at most \(\eps\).
\end{lemma}
\begin{proof}
Call jobs 1--3 the large jobs. By time 1 two large jobs must have started, since the other jobs together take less than 1. No large job finishes before 1. Hence the first pair is chosen independently of the three large processing times. By Lemma~\ref{lem:123} the expected last start is at least \(1.9\).

If job 4 or 5 starts at or after time 1, this alone raises the bound to \(2.9\). If jobs 4 and 5 start at zero, job 6 and the three large jobs all start at or after \(h\). If \(i,j\) are the first two large jobs, the last starts no earlier than \(h+\min\{P_i,P_j\}\), giving \(4h+1.9=2.3\).

In the remaining case a large job is in process at \(\eps\) and jobs 4 and 5 both start before time 1. They must run successively on the other machine. The second starts no earlier than \(h\), and the second large job no earlier than \(2h\). If \(i,j\) are the first two large jobs in order, the last large job cannot start before
\[
                    \min\{P_i,\,2h+P_j\}.
\]
Its expectation is at least 2 if the pair contains job 1. For jobs 2 and 3 in either order, \(\Pr(P_j+1\le P_i)\ge0.4\). This raises the expected minimum from \(1.9\) to at least \(1.9+0.4\cdot2h=1.98\). Adding \(h+2h\) gives \(2.28\).
\end{proof}

\subsection{Advancing one of two jobs}

Of the two jobs we would start after waiting, we can start one now and reserve the other for the end of the wait. This may change which job finishes first and hence the choice of a third job. A concavity argument bounds the loss.

\begin{lemma}\label{lem:two}
Let one machine be idle and let \(R\) be the remaining processing time on the other. Suppose \(1\le k\le4\) jobs have yet to start. Let \(W\) be the minimum elementary cost if we wait until \(R\), and \(G\) the minimum greedy cost. Then
\begin{equation}\label{eq:two}
                W-G\ge\max\{1,k/2\}\E[R].
\end{equation}
The coefficient is best possible for each \(k\).
\end{lemma}
\begin{proof}
Induct on \(k\). For one job the saving is \(\E[R]\). Let \(2\le k\le4\). If we wait, both machines become idle at \(R\). Apart from the common delay, the problem on the waiting jobs is independent of \(R\). We may therefore fix an optimal policy in relative time before observing \(R\).

This reference policy starts a pair at \(R\). Indeed, it must start at least one job, and leaving \(k-1\) jobs waiting until its completion is strictly suboptimal by induction. At most two jobs remain, so Lemma~\ref{lem:slots} allows a greedy continuation.

For \(k\ge3\), write \(J_i(s)\) for the reference choice of third job if member \(i\) alone finishes first at age \(s\). Use a fixed remaining job for impossible observations.

Consider two policies, each advancing a specified member of the pair to zero and reserving the other for \(R\). If \(i\) alone finishes first at age \(s\) and \(k\ge3\), start \(J_i(s)\). Its choice uses only the identity and age of the finisher, even before \(R\). The fourth job, if any, starts when the third job or the other member finishes, whichever occurs first. If the pair finishes together, start all remaining jobs at once. At \(R\) the reserved job uses the newly released machine, even if another start is due on the other machine.

Neither policy needs to know \(R\) before the job already in process finishes. To compare the policies, fix a realization and label the pair by its reference completion times \(x\le y\), breaking a tie by index. For \(k=4\), if the member labelled first is \(i\), set \(c=P_{J_i(x-R)}\), even in a tie. Define
\[
 f(u,v)=
 \begin{cases}
  0 & k=2,\\
  \min\{u,v\} & k=3,\\
  u+\min\{v,u+c\} & k=4 .
 \end{cases}
\]
The starts outside the pair sum to \(f(x,y)\) in the reference schedule, independently of \(c\) when \(x=y\). In the two alternatives, the pair's finish times, in reference order, are \((x-R,y)\) and \((x,y-R)\) in some order. For either vector \((u,v)\), the other starts sum to at most \(f(u,v)\). Only \(k=4\) needs checking. If \(u<v\), the job of length \(c\) starts at \(u\) by construction. If \(v\le u\), one job starts at \(v\) and the other by \(u\), regardless of the choice. Their sum is at most \(u+v=f(u,v)\).

Now \(f\) is concave, being a minimum of affine functions. Hence
\begin{align*}
 \tfrac12\{f(x-R,y)+f(x,y-R)\}
 &\le f(x-R/2,y-R/2)\\
 &= f(x,y)-(k-2)R/2.
\end{align*}
Both alternatives save \(R\) on the pair itself. Each can be made greedy without increasing any start time. Indeed a machine can be idle with work waiting only before \(R\), when the reserved job is the only job left to start. Start it then. The two policies thus save at least \(kR/2\) on average on each realization. Taking expectations and choosing the better of the two policies in advance proves \eqref{eq:two}.

For sharpness put \(R=1\). For \(k=1,2,4\) take all processing times equal to 2. The respective pairs \((W,G)\) are \((1,0),(2,1),(8,6)\). For \(k=3\) take two jobs of lengths 4 and 10, and one equally likely to take 2 or 6. Waiting gives \(W=6\). Starting \(i\) now and \(j\) at 1 costs \(1+\E[\min\{P_i,1+P_j\}]\). The minimum is \(9/2\), attained by the job of length 4 and the random job in either order.
\end{proof}

With both machines idle, an elementary policy must start at least one job. It can choose a second job at the same time without any new observation. At most four jobs remain after one start if \(n\le5\), or after two compulsory starts if \(n\le6\). Lemma~\ref{lem:two} rules out any profitable wait in either case.

\section{Three machines}\label{sec:three}

On three machines a wait can tell us which of two jobs finishes first. Even if we know we shall have two machines available at that time, the choice of the first pair can depend on how long we must wait for the third machine.

\begin{example}\label{ex:three}
Jobs 1 and 2, of type \(A\), take time 4. Jobs 3 and 4, of type \(B\), take time 3 with probability \(2/3\) and time 12 with probability \(1/3\). The auxiliary jobs 5 and 6 are each short with probability \(1-q\) and long with probability \(q\). Their short times are \(2\eps\) and \(\eps\), and their long times are \(1/2\) and 40, respectively. Take \(q=10^{-3}\) and \(\eps=10^{-12}\).
\end{example}

Suppose first that jobs 1--4 are to be scheduled on three machines. The cost of starting \(ABB\) is \(3+1/9=28/9\), and that of starting \(AAB\) is \(3+1/3\). Now suppose that only two machines are available at zero, the third becoming available at time \(R\). Table~\ref{tab:third} gives the minimum greedy cost for each initial pair.

\toptable{tab:third}{Four jobs with a third machine available at time \(R\).}
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}cccc@{}}
\toprule
\(R\) & \(AA\) & \(AB\) & \(BB\)\\
\midrule
\(1/2\) & \(25/6\) & \(67/18\) & \(\mathbf{11/3}\)\\
\(40\) & \(\mathbf{8}\) & \(26/3\) & \(88/9\)\\
\bottomrule
\end{tabular*}
\closeTable

For \(R=1/2\) the third job \(k\) is chosen before either of the first two jobs \(i,j\) can finish. Its start and the last start cost
\[
           R+\E[\min\{P_i,P_j,R+P_k\}].
\]
For \(AB\) choose a second \(B\). The result is
\[
 \tfrac12+3+\tfrac13\big(\tfrac23\cdot\tfrac12+\tfrac13\big)=\tfrac{67}{18}.
\]

For \(R=40\) the third machine is of no use. Even revealing both initial processing times just after the pair is chosen gives the same second row. With \(AB\) a short \(B\) gives a sum of 7. For a long \(B\), starting \(A\) next gives 12, whereas starting \(B\) gives \(38/3\) in expectation. With \(BB\) the sums are \(6,10,24\) for zero, one or two long jobs. With \(AA\) the two remaining jobs both start at 4.

\begin{proposition}\label{prop:three}
An elementary policy for Example~\ref{ex:three} has smaller cost than every greedy policy.
\end{proposition}
\begin{proof}
Start jobs 5 and 6. If job 6 finishes first, use the list \(B,B,A,A\). If job 5 finishes first, use \(A,A,B,B\). In either case start as many jobs as possible in the indicated order. The first list gives the preferred triple \(ABB\) if both jobs are short and the preferred pair \(BB\) if only job 6 is short. The second list gives \(AA\) when job 6 is long.

Put
\[
 D=(1-q)^2\,\frac{28}{9}
      +q(1-q)\left(\frac{11}{3}+8\right).
\]
In each of the three cases included in \(D\), the machines become available to jobs 1--4 at most \(2\eps\) later than in the comparisons above. With a fixed list, this delays each start by at most \(2\eps\). When both jobs are long the four starts are \(1/2,1/2,4.5,4.5\). The cost is therefore at most
\begin{equation}\label{eq:threeupper}
                    D+8\eps+10q^2 .
\end{equation}

Fix a greedy policy and its seed. At least one of jobs 1--4 starts at zero. Call the first such job \(i\), ordering simultaneous starts arbitrarily. If jobs 5 and 6 are short and either starts at time 3 or later, this start and the last start among jobs 1--4 already cost at least 6. Whether this occurs is determined before time 3, independently of the sizes of jobs 1--4. Hence in this case \(6(1-q)^2\) alone exceeds \eqref{eq:threeupper}.

Hence we may assume that when jobs 5 and 6 are both short, they finish by \(3\eps\), their total processing time. Three of jobs 1--4 are then in process and their expected cost, including the fourth start, is at least \(28/9\).

Change just one of jobs 5 and 6 to long. Its start is unchanged, since its processing time cannot affect its own start. At \(3\eps\) two of jobs 1--4 are in process along with the long job. The short job either started at zero and has finished, or is still waiting, since no other job can finish by \(3\eps\). If job 5 is long, it finishes by \(1/2+3\eps\). Even if the short job is then scheduled first, the third choice among jobs 1--4 precedes any of their completions. Advancing the initial pair to zero and this third start to \(1/2\) gives the first row of Table~\ref{tab:third} as lower bounds. If job 6 is long, we can omit any remaining short work and reveal the initial pair's processing times, giving the second row. With only two jobs left to start, Lemma~\ref{lem:slots} rules out any gain from waiting at the first completion of the pair.

If \(i\) is of type \(A\), the first row shows a loss of at least \(67/18-11/3=1/18\) when only job 5 is long. If \(i\) is of type \(B\), the second row gives a loss of at least \(26/3-8=2/3\) when only job 6 is long. Even ignoring the outcome with two long jobs, we obtain a cost of at least
\[
            D+q(1-q)/18>D+8\eps+10q^2 .\qedhere
\]
\end{proof}

\subsection{Why three waiting jobs do not suffice}

The pairs \(AA\) and \(BB\) in Table~\ref{tab:third} are disjoint. With only three waiting jobs any two pairs must have a member in common. We would like to start this job in advance. There is a difficulty, however. The best pair can depend on the time of the next completion as well as on which job finishes first.

\begin{lemma}\label{lem:three}
Let two jobs have remaining processing times \(X,Y\), let \(T=\min\{X,Y\}\), and suppose one machine is idle and three jobs are waiting. If an elementary policy waits until \(T\), then for some waiting job \(b\) a greedy policy starting \(b\) now saves at least
\[
                       \E[\min\{T,P_b\}]>0
\]
in expected total start time.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:slots} a best policy that waits starts two jobs at \(T\) and the third at the next completion, or all three at \(T\) in case of a tie. Call its last start \(S\).

To choose a job to advance, first minimize over pairs \(i,j\) the expected delay if only \(Y\) were still in process,
\[
                    \E[\min\{Y,P_i,P_j\}].
\]
Repeat with \(X\) in place of \(Y\). Fix one minimizing pair in each problem and choose a common member \(b\). Start it at zero and set \(U=\min\{T,P_b\}\). Denote the last start in our new schedule by \(S'\). The waiting and greedy policies have respective sums of start times
\[
                     2T+S\qquad\text{and}\qquad U+S'.
\]
If \(P_b<T\), start either waiting job at \(P_b\) and the other at the next completion, by \(T\). If \(P_b=T\) or \(X=Y\le P_b\), start both at \(T\).

Consider \(X=x<Y\). The waiting policy observes \(x\) and only that \(Y>x\). Hence its pair is fixed for this \(x\) before averaging over \(Y\) and the three unstarted jobs. If the waiting policy's pair at \(x\) contains \(b\), use its partner when \(P_b>x\). Then \(S'\le S\). Otherwise label the remaining jobs \(c,d\) so that \(b,c\) was our chosen pair for \(Y\) at zero. The waiting policy starts \(c,d\). We start \(c\) at \(x\) if \(P_b>x\). Thus
\begin{align*}
 S&=\min\{Y,x+P_c,x+P_d\},\\
 S'&\le\min\{Y,\max\{x,P_b\},x+P_c\}.
\end{align*}
The maximum allows for the case \(P_b\le x\), in which we have already ensured that \(S'\le x\).

For fixed \(x\) the two right sides coincide on \(Y\le x\). Their difference, second minus first, therefore bounds \({\bf1}_{\{X<Y\}}(S'-S)\) given \(X=x\). We may average it over the original independent laws of \(Y,P_b,P_c,P_d\). Replacing \(\max\{x,P_b\}\) by \(P_b\) lowers the second right side by exactly
\[
                         (\min\{x,Y\}-P_b)_+ .
\]
After this replacement the expected difference is nonpositive. At \(x=0\) this follows from the choice of \(b,c\). As we pass from 0 to \(x>0\), the two minima for \(b,c\) and \(c,d\) increase by
\begin{align*}
 &\min\{x,(\min\{Y,P_b\}-P_c)_+\},\\
 &\min\{x,(Y-\min\{P_c,P_d\})_+\}.
\end{align*}
The first increase never exceeds the second.

Consequently
\[
 \E[{\bf1}_{\{X<Y\}}(S'-S)\mid X=x]
 \le \E[(\min\{x,Y\}-P_b)_+].
\]
This also holds when the chosen pair at \(x\) includes \(b\), as then the left side is nonpositive. Integrating over \(X\) gives at most \(\E[(T-P_b)_+]\). Interchanging \(X,Y\) gives the same bound for \(Y<X\), and \(S'\le S\) on ties. Since \(U=T-(T-P_b)_+\), the expected saving is at least
\[
  2\E[T]-\E[U]-2\E[(T-P_b)_+]=\E[U].\qedhere
\]
\end{proof}

\begin{remark}\label{rem:3}
The last job can actually start later on average given \(X<Y\). Let \(X=2\). Give \(Y,P_b,P_c,P_d\) the upper value 20 with probabilities \(0.1,0.75,0.25,0.25\) and lower values \(2,1,2,2\), respectively. In the comparison at zero with \(Y\), the pair \(b,c\) costs \(167/80\), compared with \(169/80\) for \(c,d\). With \(X\) the costs are \(7/4\) and 2. Hence we may choose \(b\). Yet when \(X<Y\) we have \(Y=20\). Waiting and starting \(c,d\) at 2 gives a mean last start of \(4+16(1/4)^2=5\). Starting \(b\) at zero gives \(2/4+(3/4)(4+16/4)=6.5\). The saving on the first two starts matters.
\end{remark}

Lemmas~\ref{lem:slots} and \ref{lem:three} eliminate all waits with at most three jobs left to start. This proves the lower bound with six jobs and \(|B(0)|=3\). With five jobs and no initial restriction there is one further possibility. A single job starts at zero and the other four wait until it finishes at \(R\). By Lemma~\ref{lem:slots} we can fix an optimal triple for the four jobs independently of \(R\). Advance one member to zero, ignoring any earlier finish until \(R\). Start the other two at \(R\). If the advanced job has finished, start the fourth then too. Otherwise the next completion is no later than before. Any resulting wait leaves at most three jobs unstarted and can be eliminated as above.

\section{Four or more machines}\label{sec:many}

The argument for three machines suggests how to construct an example for four. Start three jobs and leave one machine idle. According to which job finishes first, we want to start one of the pairs \(1,2\), \(2,3\) and \(1,3\). No job belongs to all three pairs. The processing times must also discourage a greedy policy from changing the three jobs that we intended to start first.

\begin{example}\label{ex:many}
Let \(r=m-3\ge1\), and put
\[
 H=10^4r,\qquad L=H^{3r},\qquad M=L/(10r).
\]
Table~\ref{tab:many} specifies \(m+2\) jobs. Jobs 4 and 5 and the \(r\) jobs numbered \(6,\ldots,m+2\) are called auxiliary jobs. We refer to the last \(r\) as jobs of type \(Z\).
\end{example}

\toptable{tab:many}{Processing times and probability of the longer time.}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Job & Short & Long & Probability\\
\midrule
1 & \(3/4\) & \(M\) & \(a=3/4\)\\
2 & \(3/4\) & \(L\) & \(b=1/2\)\\
3 & \(2\) & \(L\) & \(c=1/4\)\\
\midrule
4 & \(2/H\) & \(L\) & \(1/H\)\\
5 & \(1\) & \(L\) & \(1/H^2\)\\
\(6,\ldots,m+2\) & \(H\) & \(L\) & \(1/H^3\)\\
\bottomrule
\end{tabular*}
\closeTable

Start the \(m-1\) auxiliary jobs at zero. If the first completion occurs at \(2/H\), start jobs 1 and 2. If it occurs at 1, start jobs 2 and 3. If it occurs at \(H\), start jobs 1 and 3. In each case start the remaining job as soon as possible, including at the same time if several jobs finish together. If all auxiliary jobs are long, start jobs 1--3 at \(L\).

Why these three pairs? At time \(2/H\) only jobs 1 and 2 have a chance of finishing before time 1. At time 1 the concern is that both jobs might last until \(H\), which is least likely for jobs 2 and 3. At time \(H\), if only one auxiliary job finishes, no further auxiliary job will finish before \(L\). Job 1 then provides an upper bound \(M\) on the wait for the last start, and job 3 is the least likely to be long.

\begin{proposition}\label{prop:many}
The elementary policy just described costs less than every greedy policy for Example~\ref{ex:many}.
\end{proposition}

\begin{proof}
Let \(K\) be the number of short jobs of type \(Z\). We first compute the contributions to the cost on the three events that motivated the choice of pairs. Put
\[
                        G=\tfrac34+ab/4=27/32.
\]

\emph{Jobs 4 and 5 are short.}
The first two starts among jobs 1--3 are at \(2/H\). The last is at \(2/H+3/4\) unless jobs 1 and 2 are both long, in which case it is at 1. The contribution is at most \(G+6/H\).

\emph{Job 4 is long, job 5 is short and \(K\ge1\).}
Jobs 2 and 3 start at 1. Job 1 starts by time 3 unless both are long, in which case it starts at \(H\). Multiplication by the probability of the event, at most \(1/H\), gives a contribution of at most \(bc+5/H\).

\emph{Jobs 4 and 5 are long and \(K=1\).}
The probability of this event is
\begin{equation}\label{eq:rare}
 \frac1{H^3}\,r(1-H^{-3})H^{-3(r-1)}
                  =\frac{1-H^{-3}}{10M}.
\end{equation}
The conditional cost is at most \(3H+2+acM\). The contribution is therefore at most \(ac/10+1/H\), since \(M\ge H^2\).

On the remaining outcomes with \(K\ge1\), job 5 is long and at least two auxiliary jobs are short. These outcomes contribute at most \(3H/H^2\). The remaining outcomes with \(K=0\) require job 4 or 5 to be long. They contribute at most \(3L\cdot 2/(HL)\), since \(\Pr(K=0)=1/L\). Altogether our cost is at most
\[
              G+bc+ac/10+21/H
                 =79/80+21/H<1-1/H.
\]

We show that every greedy policy costs at least \(\rho=1-1/H\). Exactly two jobs have to wait at time zero. If job 4 is one of them, both starts are at least \(3/4\). Suppose therefore that job 4 starts at zero. Write \(I\) for the nonempty subset of jobs 1--3 started at zero.

Whenever job 4 is short, the later of the two starts is at least \(3/4\), and at least 1 if jobs 1 and 2 are both long. This gives a contribution of at least \(\rho G\), common to all choices of \(I\). The following bounds concern the remaining event, on which job 4 is long.

\prose{All auxiliary jobs start at zero}
In this case \(I=\{i\}\). When job 5 is short and \(i\) is long, a partner for \(i\) must be chosen at time 1. If the partner is also long, the last job waits until at least \(H\). For \(i=1,2,3\) the respective contributions are at least
\[
               (1-H^{-2})ac,\quad
               (1-H^{-2})bc,\quad
               (1-H^{-2})bc .
\]
Indeed, conditional on its identity the partner retains its original law. Its probability of being long is at least the smaller of the remaining probabilities.

Two refinements suffice. For \(i=3\), on the earlier event that job 4 is short, the chosen partner is long with probability at least \(b\), while job 3 lasts at least 2. We may replace \(G\) there by \(3/4+b/4\). For \(i=2\), consider also the event in \eqref{eq:rare} with job 2 long. At time \(H\) the choice of job 1 or 3 gives an expected last start of at least \(aM\) or \(cL\), respectively. The smaller is \(aM\). This adds at least \(\rho ab/10\) to the cost. Dividing by \(\rho\), the three lower bounds are
\[
\begin{array}{ccl}
 i=1 & G+ac &=33/32,\\
 i=2 & G+bc+ab/10 &=161/160,\\
 i=3 & 3/4+b/4+bc &=1 .
\end{array}
\]

\prose{Some auxiliary job is postponed}
If job 5 is postponed, consider the event that jobs 1--4 are all long. Both waiting jobs start at or after \(H\), adding at least \(2abc=3/16>1-G\) to \(\rho G\).

Suppose job 5 starts at zero. If \(I=\{2,3\}\), exactly one job of type \(Z\) is postponed. With probability \(bc/L\) every job in process has length \(L\), adding at least \(2bc\). If \(I=\{1,2,3\}\), two jobs of type \(Z\) are postponed, so \(r\ge2\). With probability \(abcH^3/L\) all jobs in process are long, so even the first of the two starts contributes at least \(abcH^3/(10r)>1\).

There remains an initial pair containing job 1, with one job of type \(Z\) postponed. Suppose job 4 and both members of the pair are long and job 5 is short. At time 1 the policy can start the postponed job of type \(Z\), in which case the last start is at least \(H\). If instead it starts the remaining job among 1--3, the probability that this job and all \(r-1\) running jobs of type \(Z\) are long is at least \(cH^{-3(r-1)}\). None of these lengths is known at time 1. The expected last start is therefore at least
\[
                 cH^{-3(r-1)}M=cH^3/(10r)\ge H .
\]
Either choice adds at least \((1-H^{-2})ac\) to \(\rho G\). This proves the lower bound in all cases.
\end{proof}

\section{Continuous processing times}\label{sec:cont}

One feature of Example~\ref{ex:two} may appear essential. Two jobs started together can finish together, an event of probability zero for independent continuous processing times. We start with the examples that do not depend on a tie.

\begin{proposition}\label{prop:cont}
All entries in Table~\ref{tab:main} can be attained with absolutely continuous processing times.
\end{proposition}

\begin{proof}
Add to each processing time an independent uniform random variable on \([0,\delta]\). To require \(m\) starts at zero, include also a job uniform on \([\delta/2,\delta]\), started at time zero. Our policies ignore its completion. Take \(\delta\) as in Lemma~\ref{lem:round}. The minimum cost in the competing class, greedy or elementary, is at least its value for the discrete instance. It suffices to show that the policies giving the strict improvements incur arbitrarily little extra cost.

In Example~\ref{ex:between} set \(t_{\rm tent}=\eps+\delta\). At earlier completions start nothing and retain the same deadline. At the deadline all short auxiliary jobs have finished and all long ones are still in process. In Examples~\ref{ex:three} and \ref{ex:many}, the first auxiliary completion still identifies the same list if \(\delta\) is small enough. In Example~\ref{ex:many}, use the prescribed pair first and the remaining job last. If all auxiliary jobs are long, fix the list \(1,2,3\). In both examples the first two jobs on the list can start at the first auxiliary completion, since one machine is already idle.

For this comparison, take the availability of an idle machine to be the time at which the list is begun. For any fixed list, start times are continuous functions of the machine availability times and the processing times. Indeed, at each step we replace the earliest availability time by that time plus the next processing time and reorder. Increasing the arguments by at most \(\delta\) thus delays each start by at most \((n+1)\delta\). The strict inequalities persist for sufficiently small \(\delta\).

\prose{Two machines}
We modify Example~\ref{ex:two} so that job 4 finishes first when both jobs are short and job 5 finishes first when both are of intermediate length. Starting either job \(\eps\) earlier reverses one of these orders.

\begin{example}\label{ex:offset}
Keep jobs 1--3 and 6 of Example~\ref{ex:two}. Give jobs 4 and 5 the following processing times, with probabilities in parentheses. As before, \(q=10^{-3}\), \(h=1/10\) and \(\eps=10^{-9}\).
\end{example}

\toptable{tab:offset}{Processing times before the addition of the uniform variables.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
 & Job 4 & Job 5\\
\midrule
Short & \(h\quad(1-2q)\) & \(h+\eps/2\quad(1-q)\)\\
Intermediate & \(20+\eps/2\quad(2q)\) & \(20\quad(q/2)\)\\
Long & --- & \(40\quad(q/2)\)\\
\bottomrule
\end{tabular*}
\closeTable

First consider the discrete distributions in Table~\ref{tab:offset}. For comparison, start jobs 4 and 5 together at zero, omit job 6 and suppress the offsets \(\eps/2\). Give the scheduler advance knowledge of the two lengths. The cost for jobs 1--3 is three times the earlier completion plus \(1.9\) for equal lengths or \(9.2\) for unequal lengths. Table~\ref{tab:offsetcost} gives the costs. Denote their expectation by \(D\).

\toptable{tab:offsetcost}{Costs when both lengths are known. In row 2, longer means intermediate or long.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clcc@{}}
\toprule
 & Jobs 4 and 5 & Probability & Cost\\
\midrule
1& Short, short & \((1-2q)(1-q)\)& \(2.2\)\\
2& Short, longer & \((1-2q)q\)& \(9.5\)\\
3& Intermediate, short & \(2q(1-q)\)& \(9.5\)\\
4& Intermediate, intermediate & \(q^2\)& \(61.9\)\\
5& Intermediate, long & \(q^2\)& \(69.2\)\\
\bottomrule
\end{tabular*}
\closeTable

As before, start job 6 alone and jobs 4 and 5 together at its completion. If job 4 finishes first and is short, start job 3. If job 5 finishes next, start job 2 and then job 1. If job 3 finishes next, start job 1 and then job 2. This treats rows 1 and 2. In row 3 job 5 finishes first and is short, so use \(1,3,2\). In rows 4 and 5 the order of completion identifies the row. Use \(3,2,1\) if job 5 finishes first, and \(1,3,2\) if job 4 finishes first.

First change the comparison list in row 2 from \(1,3,2\) to \(3,1,2\). This raises its one-machine cost from \(9.2\) to \(9.4\). All other rows use optimal lists. Now compare the same list on each realization. Jobs 4 and 5 start at \(\eps\) and the three subsequent starts are delayed by at most \(\eps+\eps/2\) each. Thus our cost is at most
\begin{equation}\label{eq:offset}
                    D+0.2(1-2q)q+7\eps .
\end{equation}

It remains to check greedy policies. By Lemma~\ref{lem:other}, unless jobs 4 and 5 start at zero and \(\eps\) in some order, the cost is at least \(2.28(1-2q)(1-q)>2.27\). The bound in \eqref{eq:offset} is less than \(2.224\). Consider the two remaining orders. The gap \(\eps\) between starts exceeds the offset \(\eps/2\). Thus the earlier job finishes first whenever the two lengths belong to the same group.

Suppose job 4 starts first. In rows 1 and 2 it finishes first at \(h\). In rows 4 and 5 it finishes first at \(20+\eps/2\). Within each pair of rows the observations are identical when job 4 finishes. As in \eqref{eq:choice}, the two contributions to the excess over \(D\) are at least
\begin{align*}
 &\min\{0.1(1-2q)(1-q),\,0.2(1-2q)q\}\\
 &\hspace{25mm}=0.2(1-2q)q,\\
 &\min\{0.1q^2,\,0.2q^2\}=0.1q^2 .
\end{align*}
If job 5 starts first, it finishes first at \(h+\eps/2\) in both rows 1 and 3. These rows are then indistinguishable, giving a loss of at least
\[
 \min\{0.1(1-2q)(1-q),\,0.4q(1-q)\}=0.4q(1-q).
\]
When job 4 starts first, the two losses add. In either order the excess over \(D\) is at least \(0.2(1-2q)q+0.1q^2\), which exceeds the extra cost in \eqref{eq:offset} by at least \(93\eps\).

Finally take \(a=\eps/2\) and \(0<\delta<\eps/14\). The offsets still determine the order of completion within each group, and the observed processing times identify the groups. The policy therefore uses the same list in each row. By the list argument, the common start of jobs 4 and 5 shifts by at most \(\delta\) and each later start by at most \(7\delta\). The total increase is at most \(6\cdot7\delta<3\eps\), whereas Lemma~\ref{lem:round} preserves the greedy lower bound. This leaves a strict improvement even with the additional job.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:slots} and Proposition~\ref{prop:between} give the last two rows of Table~\ref{tab:main}, since every greedy policy is elementary. Lemma~\ref{lem:slots} and Proposition~\ref{prop:many} give the row for \(m\ge4\). The first row follows from Lemmas~\ref{lem:two} and \ref{lem:three} and Propositions~\ref{prop:two} and \ref{prop:three}. Lemma~\ref{lem:round} supplies the additional job in the last column. The examples in Sections~\ref{sec:between}--\ref{sec:many} use at most two positive processing times per job. Proposition~\ref{prop:cont} gives the assertion for continuous distributions.
\end{proof}

\section{Final remark}

It matters that both possible processing times are positive. Consider instead a job \(j\) taking time 0 or a known time \(\ell_j>0\). The scheduler learns its duration as soon as it starts. If all jobs are of this form, there is an optimal greedy policy \cite[Lemma 1]{Bern}. In Example~\ref{ex:two} the scheduler can affect what will be known at the first completion of jobs 4 and 5 simply by choosing when to start them.

For exponential processing times the equal-weight problem has a greedy optimum \cite{WVW}. Uetz \cite{Uetz,Dag} asks whether the same holds for arbitrary weights on three or more machines.

\end{document}